%% file: main-overview.tex
\documentclass[a4paper,reqno]{amsart}
\usepackage{marginnote}
\input{preamble}

\hypersetup{
  pdftitle={Wilson's conjecture for omega-categorical groups (ChatGPT 6.3 generated file and proof)},
  pdfsubject={Nilpotence of omega-categorical p-groups}
}
\setlist[enumerate,1]{label=(\arabic*),ref=\arabic*,itemsep=8pt,
  parsep=1.5pt,topsep=5pt,listparindent=1.2em}
\newcommand{\oc}{$\omega$-categorical}
\newcommand{\nc}[1]{\vect{#1}^{G}}
\DeclareMathOperator{\Ann}{Ann}
\newcommand{\DET}{d'Elb\'ee and Traustason}
\newcommand{\DE}{d'Elb\'ee}
\newcommand{\remarkhead}[1]{\par\smallskip\noindent\emph{#1}\enspace\ignorespaces}
\newcommand{\proofcredit}{}
\newcommand{\step}[3]{%
  \item\label{#1}\pdfbookmark[2]{#2}{mark-#1}%
  \afbf{#3}\enspace\ignorespaces}

\begin{document}
\nolinenumbers
\title[Wilson's conjecture for omega-categorical groups]{%
  \afbf{Wilson's conjecture for omega-categorical groups}\\[2pt]
  \proofcredit}




\date{\today}
\maketitle

\begin{center}
  \begin{minipage}{.8\textwidth}
    \section*{Abstract}
    \centering We prove the Wilson conjecture for omega-categorical groups.
  \end{minipage}
\end{center}

\section*{Preliminary remarks}
\begin{theorem*}
For every prime $p$, every \oc{} $p$-group is nilpotent.
\end{theorem*}

We argue in two parts. In Part~I we show that a characteristically simple
\oc{} $p$-group is abelian as soon as it contains a nontrivial toastie.
In \hyperref[parttwo]{Part~II} we choose a counterexample of least exponent,
pass to a characteristically simple section with no nontrivial toasties,
and construct one.

We write $a^g=g^{-1}ag$, $[a,g]=a^{-1}a^g$ and $\nc{a}=\vect{a^g\mid g\in G}$.
Commutators are left-normed and maps act on the right. Thus $(v)fg=((v)f)g$.

We may work with countable groups, since a bound on the nilpotency class
transfers from a countable elementary submodel. By Ryll-Nardzewski,
$\Aut(G)$ has finitely many orbits on tuples of any fixed length,
also after fixing finitely many parameters. Invariant relations are definable
over these parameters, and interpretable structures are finite or \oc.
Moreover $G$ is locally finite, since the subgroup generated by a finite
tuple is fixed pointwise by its stabilizer.

\section{Part I. The case of a nontrivial toastie}\label{partone}
\begin{proposition}
Let $G$ be a countable \oc{} characteristically simple
$p$-group. If $\nc{a}$ is abelian for some $1\ne a\in G$, then $G$ is elementary abelian.
\end{proposition}

We adapt to groups the argument of \DET{} for toastie Lie algebras
\cite[Theorem~3.4 and Corollary~3.5]{delbeetraustason2026}.
\begin{enumerate}
\step{toast}{1. Toasties}{Toasties.}
Following \DE~\cite[Definition~4.1]{delbee4engelchar3} and \DET~\cite[Definition~2.4]{delbeetraustason2026},
we call $a\in G$ a \emph{toastie} if $\nc{a}$ is abelian. Write $S=S(G)$ for
the set of toasties. We have
\begin{equation}\label{toastie}
 a\in S\quad\Longleftrightarrow\quad [a,a^g]=1\ \text{for all }g\in G
 \quad\Longleftrightarrow\quad [g,a,a]=1\ \text{for all }g\in G .
\end{equation}
For the first equivalence, conjugate $a^x$ and $a^y$ by $x^{-1}$. For the second,
use $[g,a]=(a^g)^{-1}a$. Thus $S$ is precisely the union of the abelian normal
subgroups of $G$.

By hypothesis $S\ne\{1\}$. Suppose towards a contradiction that $G$ is nonabelian.
Then $Z(G)=1$, by characteristic simplicity.

\step{width}{2. Bounded generation and k-strongness}{Bounded generation and $k$-strongness.}
Let $S_p=\{s\in S\mid s^p=1\}$. Taking a suitable power of a nonidentity
toastie gives a toastie of order $p$. Hence $\vect{S_p}$ is a nontrivial
characteristic subgroup of $G$, so $G=\vect{S_p}$.

Write $S_p^i$ for the set of products of $i$ elements of $S_p$. These sets form
an increasing sequence since $1\in S_p$, and their union is $G$ since
$S_p=S_p^{-1}$. The least $i$ for which $g\in S_p^i$ is constant on the
$\Aut(G)$-orbit of $g$. There are finitely many such orbits. Thus
\begin{equation}\label{width-eq}
                              G=S_p^{k-1}\qquad\text{for some }k\geq2 .
\end{equation}
As in \cite[Definition~2.6 and Lemma~2.7]{delbeetraustason2026}, call $G$ \emph{$k$-strong}
if $\nc{g}$ is nilpotent of class at most $k-1$ for every $g\in G$. We claim that
the same $k$ works. Write $g=s_1\cdots s_{k-1}$ with $s_i\in S_p$. Then
\[
                        \nc{g}\leq \nc{s_1}\cdots\nc{s_{k-1}} .
\]
Each factor on the right is abelian and normal. In a commutator of weight $k$
with entries from these factors some factor occurs twice. From its first occurrence
the successive commutators belong to that factor by normality, and the second
occurrence makes the commutator trivial. Such commutators generate the $k$th term
of the lower central series of the product, since the union of the factors is an
invariant generating set. This proves the claim.

\step{algebra}{3. The enveloping conjugation algebra}{The \textquotedblleft enveloping\textquotedblright{} conjugation algebra.}
For $a\in S_p$ the group $\nc{a}$ is elementary abelian. Put
\[
                    V_a=[\nc{a},G],\qquad V=\bigoplus_{a\in S_p}V_a .
\]
Each $V_a$ is a normal subgroup of $G$ and an $\F_p$-vector space. We take the
external direct sum, since the subgroups $V_a$ need not commute with one another.
Whenever we take an intersection of two summands inside $G$, we mean the
intersection of their natural images in $G$.

For $g\in G$ denote by $D_g$ the automorphism of $V$ acting on each summand by
conjugation by $g$. With $1$ the identity of $\End_{\F_p}(V)$ we have
\[
       (v)D_g=v^g,\qquad (v)(D_g-1)=v^{-1}v^g=[v,g]
\]
in multiplicative notation. Let $A$ be the associative subalgebra of $\End_{\F_p}(V)$
generated, without adjoining $1$, by the $D_g-1$. Since $D_gD_h=D_{gh}$,
\[
 (D_g-1)(D_h-1)=(D_{gh}-1)-(D_g-1)-(D_h-1),\qquad
 A=\Span_{\F_p}\{D_g-1\mid g\in G\}.
\]
In particular, an element of $A$ acts by the same linear combination of
conjugation differences on every summand. If $v\in V_a\cap V_b$ inside $G$, its
two images under this element agree inside $G$. We shall use this in Step~\ref{prime}.
Each $\sigma\in\Aut(G)$ carries $V_a$ onto $V_{a^\sigma}$ and
acts on $A$ by $D_g-1\mapsto D_{g^\sigma}-1$.

We have $A\ne0$. Indeed, for $1\ne a\in S_p$, $V_a\ne0$ since $Z(G)=1$.
If $A=0$, then $V_a\leq Z(G)$, again a contradiction.

Also $A$ is locally nilpotent. Any finite subset of $A$ lies in the image of
the augmentation ideal of $\F_p H$ for some finite $p$-subgroup $H$ of $G$.
This ideal is the span of the $h-1$, $h\in H$, and is nilpotent. To see this,
induct on $|H|$. For $H\ne1$, take $z\in Z(H)$ of order $p$. The kernel of
$\F_p H\to\F_p[H/\vect{z}]$ is generated by the central element $z-1$, whose $p$th
power is zero. By induction some power of the augmentation ideal lies in this
kernel, as required.

\step{pi}{4. A is a PI algebra}{$A$ is a PI algebra.}
We seek a nonzero polynomial in noncommuting variables over $\F_p$ which vanishes
on $A$. We adapt the permutation argument of \DET~\cite[Theorem~2.10]{delbeetraustason2026},
which goes back to Vaughan-Lee and Zel'manov~\cite{VaughanLeeZelmanov1999}. The point here is that
$D_{gh}-1$ has a product term in addition to $D_g-1$ and $D_h-1$.

Put $A^1=A+\F_p 1$. For $a,s\in S_p$ we have
$(V_a)(D_s-1)\subseteq V_a\cap\nc{s}$ inside $G$.
The intersection is preserved by $A^1$ and $s$ centralizes $\nc{s}$. Hence
\begin{equation}\label{second}
                 (D_s-1)A^1(D_s-1)=0\qquad(s\in S_p).
\end{equation}
In the terminology of \cite[Definition~2.14]{delbeetraustason2026}, $D_s-1$ is a second-order
element. More generally, for $g\in G$ and $u_1,\ldots,u_{k-1}\in A^1$,
\begin{equation}\label{repeated}
            (D_g-1)u_1(D_g-1)\cdots u_{k-1}(D_g-1)=0 .
\end{equation}
Indeed, by~\eqref{width-eq} we can write $g=s_1\cdots s_{k-1}$ with $s_i\in S_p$.
Put $b_i=D_{s_i}-1$. Expand each of the $k$ occurrences of $D_g-1$ as
\begin{equation}\label{expand}
             D_g-1=(1+b_1)\cdots(1+b_{k-1})-1 .
\end{equation}
Each occurrence contributes at least one of the $k-1$ letters. Some letter
occurs twice, so every term vanishes by~\eqref{second}.

Now take \emph{$k$} elements $s_1,\ldots,s_k\in S_p$ and set $b_i=D_{s_i}-1$.
Use~\eqref{repeated} with $g=s_1\cdots s_k$. In the expansion, terms using a
label twice vanish. The only terms left take a single letter from each copy of
$D_g-1$ and use every label exactly once. Hence
\begin{equation}\label{permutation}
              \sum_{\pi\in\fS_k} b_{\pi(1)}u_1b_{\pi(2)}
                        \cdots u_{k-1}b_{\pi(k)}=0 .
\end{equation}
Each ordering occurs with coefficient one before collecting equal terms.
In particular, the argument involves no division by $k!$.

There is one point to note here. We have used two expressions for the same
element $g$. Its expression as a product of $k-1$ toasties gives~\eqref{repeated}.
We are then free to apply~\eqref{repeated} to a product of $k$ toasties chosen
independently.

\pagebreak[3]
\noindent
\emph{How do we obtain an identity on the whole of $A$?}
In~\eqref{permutation} we can only substitute letters $b_i=D_{s_i}-1$,
where $s_i\in S_p$. By~\eqref{expand}, $A$ is spanned by words of lengths
$1,\ldots,k-1$ in these letters. We therefore need a single identity valid for
all choices of these lengths.

Consider $n$ labelled letters $b_1,\ldots,b_n$ and an ordering of their product.
If the sequence of labels has a decreasing subsequence of length $k$, apply
\eqref{permutation} at these $k$ positions, taking for the $u_i$ the intervening
words, possibly empty. Keep the initial and final words fixed. Of all the
orderings of the chosen labels, the decreasing one is lexicographically last.
We can therefore express our word as a linear combination of words strictly
smaller in the lexicographic order. Iterating, we are left with permutations
having no decreasing subsequence of length $k$. Fixing the choices in this
procedure makes all coefficients independent of the values of the letters.

There are at most $(k-1)^{2n}$ such permutations. Indeed, colour each position
by the length of the longest decreasing subsequence ending there. There are
$k-1$ colours available. The labels of any given colour occur in increasing
order, since a smaller label coming later would extend a decreasing subsequence.
Thus the permutation is determined by the colour of each position and the colour
of each label.

Choose $m$ such that
\[
                        m!>\left(\sum_{j=1}^{k-1}(k-1)^{2j}\right)^m.
\]
For each choice $1\leq r_1,\ldots,r_m\leq k-1$, partition $n=r_1+\cdots+r_m$
distinct labels into successive blocks of lengths $r_1,\ldots,r_m$. For
$\pi\in\fS_m$, put the blocks in the order $\pi(1),\ldots,\pi(m)$, leaving
the order within each block unchanged. Record the coefficients of the reduced
word. Concatenate these vectors over all choices of the lengths. The resulting
vector for $\pi$ has at most
\[
 \sum_{r_1,\ldots,r_m=1}^{k-1}(k-1)^{2(r_1+\cdots+r_m)}
                  =\left(\sum_{j=1}^{k-1}(k-1)^{2j}\right)^m
\]
coordinates. The $m!$ vectors are linearly dependent over $\F_p$. Taking the
coefficients of a nontrivial dependence, we obtain a nonzero polynomial
\[
                   \sum_{\pi\in\fS_m}\lambda_\pi X_{\pi(1)}\cdots X_{\pi(m)}
\]
which vanishes whenever the $X_i$ are words of the prescribed lengths, for
every choice of those lengths. By multilinearity it vanishes on $A$. This
proves that $A$ is a PI algebra.

\step{prime}{5. A is verbally prime}{$A$ is verbally prime.}
We first prove the following stronger assertion, in the spirit of
\cite[Lemma~3.3]{delbeetraustason2026}.
\begin{equation}\label{annihilator}
 \begin{gathered}
  \text{If }0\ne U\leq A\text{ is an }\Aut(G)\text{-invariant subspace and }x\in A,\\[-2pt]
                         Ux=0\quad\Longrightarrow\quad x=0 .
 \end{gathered}
\end{equation}
For $t\in S_p$ put $W_t=(V_t)U$, taking the span of all $(v)u$ with $v\in V_t$
and $u\in U$. Viewed inside $G$, $W_t$ is normal. Indeed, for $g\in G$,
\[
           ((v)u)D_g=((v)D_g)(D_g^{-1}uD_g)\in W_t ,
\]
since $D_g^{-1}(D_h-1)D_g=D_{h^g}-1$ for every $h\in G$. Thus conjugation
by $D_g$ on $A$ is the action of the inner automorphism induced by $g$,
and preserves $U$. The $W_t$ are permuted by $\Aut(G)$,
and at least one is nonzero since $U\ne0$.
Characteristic simplicity gives $\vect{W_t\mid t\in S_p}=G$.

Suppose $Ux=0$. Then $x$ kills $W_t$ in the $t$-summand. Fix $s\in S_p$.
For $w\in W_t$ we have $[s,w]\in V_s\cap W_t$. Both subgroups are normal,
so the same holds for all conjugates of $[s,w]$. By the agreement on
intersections in Step~\ref{algebra}, $x$ kills these elements in the $s$-summand
as well.

\smallskip\noindent
\emph{Why did we take $V_s$ rather than $\nc{s}$?}
The subgroup generated by these conjugates, as $t$ and $w$ vary, is precisely
$V_s$. Indeed, modulo this normal subgroup, $s$ commutes with every $W_t$,
and hence with $G$. Its normal closure is therefore central in the quotient.
This proves the reverse inclusion. Thus $(V_s)x=0$ for every $s$, and $x=0$
in $\End_{\F_p}(V)$. This proves~\eqref{annihilator}. Had we worked on $\nc{s}$,
the same argument would only have shown that $x$ kills $[\nc{s},G]$.

\pagebreak
\noindent
Recall that $A$ is \emph{verbally prime} if, for polynomials $f(\vec x)$ and
$g(\vec y)$ in disjoint sets of noncommuting variables, whenever
$f(\vec x)g(\vec y)$ vanishes identically on $A$, one of the two factors does.
We take polynomials over $\F_p$ without constant term. Suppose that $f$ does
not vanish identically and put
\[
              U=\Span_{\F_p}\{f(a_1,\ldots,a_m)\mid a_1,\ldots,a_m\in A\}.
\]
This is a nonzero $\Aut(G)$-invariant subspace. As the two
sets of variables are disjoint, $U$ is annihilated on the right by each
value of $g$. By~\eqref{annihilator}, each such value is zero.

\step{germs}{6. Germs and the centre of A}{Germs and the centre of $A$.}
We use the following result of Kemer and Belov, in the form recalled in
\cite[Fact~3.2]{delbeetraustason2026}.

\smallskip
\emph{Every nonzero verbally prime PI algebra admits a nonvanishing central
polynomial.}
\smallskip

By Steps~\ref{algebra}--\ref{prime}, this applies to $A$. Thus there is a
polynomial $f$ such that $f(\vec a)b=bf(\vec a)$ for all tuples $\vec a$ from
$A$ and all $b\in A$, with $f(\vec a)\ne0$ for at least one tuple. We use only
the consequence
\begin{equation}\label{centre}
                               B=Z(A)\ne0 .
\end{equation}
Since $A$ is locally nilpotent, $B$ is a commutative nilring. To apply
Cherlin's theorem we would like $B$ to be $\omega$-categorical. We do not know
this for $B$ itself, so we evaluate at one element, as in
\cite[Theorem~3.1]{delbee4engelchar3} and \cite[Theorem~2.18]{delbeetraustason2026}.

Fix $s\in S_p$ and $a\in V_s$. The \emph{ring of germs of $B$ at $a$} is
\[
 B_a=B/\Ann_B(a),\qquad \Ann_B(a)=\{f\in B\mid (a)f=0\}.
\]
Commutativity makes $\Ann_B(a)$ a two-sided ideal. Evaluation identifies $B_a$
with the additive subgroup $(a)B$ of $V_s$ equipped with the product
\[
                            (a)f\cdot(a)g=(a)fg.
\]
For example, if $(a)g=(a)g'$, then $(a)fg=(a)gf=(a)g'f=(a)fg'$.
This explains where we use commutativity.

Here is the advantage of choosing $a$ in a single summand. We have
\[
                        (a)B\subseteq V_s\subseteq G .
\]
The stabilizer of $(s,a)$ in $\Aut(G)$ acts on $(a)B$ by ring
automorphisms. Indeed, it preserves $V_s$ and $B$, and for every $\sigma$
in this stabilizer we have
\[
  ((a)f)^\sigma=(a)f^\sigma,\qquad
  ((a)fg)^\sigma=(a)f^\sigma g^\sigma .
\]
The stabilizer has finitely many orbits on $G^j$ for every $j$, hence also
on the invariant subset $((a)B)^j$. Thus $B_a$ is finite or $\omega$-categorical.
It is a commutative nilring as a quotient of $B$. By Cherlin's theorem
\cite{cherlinnilringI}, recalled in \cite[Fact~1.2]{delbeetraustason2026}, $B_a$ is nilpotent.

\step{finish}{7. Conclusion}{Conclusion.}
The least $r\geq1$ such that $(a)B^r=0$ depends only on the
$\Aut(G)$-orbit of $(s,a)$. There are finitely many such
orbits. Taking the maximum gives $(V_s)B^r=0$ for every $s\in S_p$,
hence $B^r=0$ as an algebra of endomorphisms of $V$.

Take $r$ least with $B^r=0$. Since $B\ne0$, $r\geq2$ and $U=B^{r-1}$
is a nonzero $\Aut(G)$-invariant subspace of $A$. But $UB=0$,
contradicting~\eqref{annihilator}. Thus $G$ is abelian. Its subgroup of
elements killed by $p$ is nontrivial and characteristic, so it is all of $G$.
\hfill\qedsymbol
\end{enumerate}

\newpage
\section{Part II. Constructing a nontrivial toastie}\label{parttwo}
\noindent
We now prove the theorem. Throughout this part we write $D_g=g-1$ in the
group algebra and also for its image in a quotient. Thus, on a conjugation
module, $D_g$ acts as the operator denoted by $D_g-1$ in Part~I. In particular,
in multiplicative notation $(u)D_g=[u,g]$.

\begin{enumerate}
\step{least}{1. A counterexample of least exponent}{A counterexample of least exponent.}
We give the reduction to characteristically simple groups
recalled in \DE~\cite[Fact~2.4]{delbee2024engel3}. We shall also need the soluble case
in Step~\ref{centralizers}. Write $[M,{}_0 Q]=M$ and
$[M,{}_{i+1} Q]=[[M,{}_i Q],Q]$.

\remarkhead{The soluble case.}
Suppose that a nilpotent locally finite $p$-group $Q$ acts on an elementary
abelian $p$-group $M$, and that the two sorts, together with the action,
form a finite or \oc{} structure. We claim that $[M,{}_n Q]=1$ for some $n$.

We argue by induction on the nilpotency class of $Q$, the case $Q=1$ being
clear. Put $Z=Z(Q)$ and let $B$ be the algebra of endomorphisms of $M$
spanned by the $D_z$, $z\in Z$. Then $B$ is commutative and locally nilpotent,
by the augmentation ideal argument in Part~I, Step~\ref{algebra}. For each
$a\in M$ we can repeat Part~I, Step~\ref{germs}. Indeed, the stabilizer of $a$
in the automorphism group of the two-sorted structure acts on the ring of
germs $(a)B$ by automorphisms, with finitely many orbits on tuples of every
fixed length. Cherlin's theorem~\cite{cherlinnilringI} makes $(a)B$ nilpotent.
The finitely many orbits on $M$ give a uniform $r$ with $(M)B^r=0$.

The terms of the filtration
\[
             M\ \supseteq\ (M)B\ \supseteq\ (M)B^2\
                 \supseteq\ \cdots\ \supseteq\ (M)B^r=0
\]
are $Q$-invariant by centrality of $Z$, and definable by invariance under
automorphisms of the two-sorted structure. On each successive quotient $Z$
acts trivially. The action of $Q/Z$ on that quotient is interpretable,
so induction applies. Adding the bounds for these quotients proves the claim.

Every countable \oc{} group has a finite series of characteristic subgroups
with characteristically simple factors. Indeed, there are only finitely many
characteristic subgroups, and a characteristic subgroup of a factor of a
maximal such series lifts to a characteristic subgroup of the whole group.
All these sections are finite or \oc. If the group is a soluble $p$-group,
the nontrivial factors are elementary abelian, by considering first their
derived subgroups and then the elements killed by $p$.

Let $L$ be a nontrivial soluble \oc{} $p$-group. Induct on the length of
this series, taking
$M$ to be the first nontrivial term. Then $Q=L/M$ is nilpotent by induction
and acts on $M$ by conjugation. This action is interpretable in $L$.
Some term of the lower central series of $L$ lies in $M$, and the claim
makes a later term trivial.

\remarkhead{The choice of $G$.}
Fix $p$ and suppose towards a contradiction that a nonsoluble \oc{} $p$-group
exists. Its exponent is finite, since element orders are constant on orbits.
Let $q=p^e$ be the least exponent of such a group and put $h=q/p$.
Take a characteristic series as above in a countable example of exponent $q$.
It has a nonsoluble factor $G$, since solubility is closed under extensions.
The factor $G$ has exponent $q$ by minimality. Thus $G$ is
characteristically simple and nonabelian. Its derived subgroup is characteristic
and nontrivial, and Part~I gives
\begin{equation}\label{no-toast}
                       G=G',\qquad S(G)=\{1\}.
\end{equation}

\step{powers}{2. Perfect subgroups}{Perfect subgroups.}
Let $P\leq G$ be perfect, i.e.\ $P=P'$, and definable, possibly with parameters.
The subgroup $\vect{x^h\mid x\in P}$ is invariant under the stabilizer of the
defining parameters, hence definable. The quotient is perfect, has exponent
dividing $h$, and is finite or \oc. By minimality of $q$ it is soluble,
hence trivial. Thus $P$ is generated by its $h$th powers.

The least number of such powers needed to express an element of $P$ is
constant on each orbit of that stabilizer. Hence for some $r=r(P)$,
\begin{equation}\label{power-width}
                P=\{x_1^h\cdots x_r^h\mid x_1,\ldots,x_r\in P\}.
\end{equation}
The bound may depend on the defining parameters of $P$. No assumption that
$h>1$ has been made. If $q=p$ then $h=1$ and~\eqref{power-width} holds with
$r=1$.

\step{test}{3. Where can we let G act?}{Where can we let $G$ act?}
In Part~I the abelian normal subgroups of $G$ supplied the modules on which
we let $G$ act. By~\eqref{no-toast} we have lost all these modules.
Let $G^*$ range over the countable elementary extensions of $G$. In each
$G^*$ consider all elementary abelian subgroups $W$ normalized by the
original $G$. We make no definability assumption on $W$. Conjugation
makes $W$ a right $\F_p G$-module, and $W\cap G=1$ by~\eqref{no-toast}.

Let $\cK$ be their common annihilator in $\F_p G$. Thus
\begin{equation}\label{test-ideal}
 \cK=\{\alpha\in\F_p G\mid (W)\alpha=0
           \text{ for every such pair }(G^*,W)\}.
\end{equation}
This is an $\Aut(G)$-invariant two-sided ideal. Indeed,
$\sigma\in\Aut(G)$ acts on the basis $G$ of $\F_p G$ and extends
linearly to an algebra automorphism. Extend $\sigma$ to a bijection of the
underlying set of $G^*$, fixing the elements outside $G$, and transport
the group law along this bijection. The new group is again an elementary
extension of $G$. If $\widehat\sigma$ denotes the resulting isomorphism,
then $W^{\widehat\sigma}$ is one of the groups under consideration and
\[
           ((u)\alpha)^{\widehat\sigma}
              =(u^{\widehat\sigma})\alpha^\sigma
              \qquad(u\in W,\ \alpha\in\F_p G).
\]

\remarkhead{Faithfulness.}
We claim that for every $1\ne x\in G$ some $W$ detects $x$, i.e.\ $[W,x]\ne1$.
Let $K$ be a finite subgroup of $G$ containing $x$. Choose an abelian normal
subgroup $A$ of $K$ maximal for inclusion, and put
\[
     A[p^i]=\{a\in A\mid a^{p^i}=1\},\qquad W_K=A[p],\qquad C=C_K(W_K).
\]
We have $C_K(A)=A$. Otherwise the nontrivial normal subgroup $C_K(A)/A$
of the finite $p$-group $K/A$ meets its centre nontrivially. Adjoining to $A$
a representative of a nonidentity element of this intersection gives a
larger abelian normal subgroup.

The point is that the class of $C$ is bounded independently of $K$. Indeed,
\[
                     [A[p^i],C]\leq A[p^{i-1}]
                           \qquad(1\leq i\leq e),
\]
since $[a,c]^{p^{i-1}}=[a^{p^{i-1}},c]=1$ for $a\in A[p^i]$ and $c\in C$.
Let $N$ be the ring of endomorphisms of $A$ sending each $A[p^i]$ into
$A[p^{i-1}]$. Then $N^e=0$ and the image of $C$ on $A$ lies in $1+N$.
As $[1+N^i,1+N^j]\leq 1+N^{i+j}$, by commuting the two factors modulo
$N^{i+j}$, we have $\gamma_e(C)\leq C_K(A)=A$. The same filtration gives
$[A,{}_e C]=1$. Thus $\gamma_{2e}(C)=1$.

Now $\nc{x}$ cannot be nilpotent, since its centre would be a nontrivial
abelian normal subgroup of $G$. A nontrivial commutator of weight $2e$
in $\nc{x}$ involves only finitely many conjugates of $x$. Include their
conjugators in $K$. For every such $K$ we have $x\notin C$, since $C$ is
normal in $K$ and otherwise $\vect{x}^K\leq C$.

By compactness there is an element $u$ of order $p$ in some countable
$G^*\succcurlyeq G$ such that
\[
          [u,x]\ne1,\qquad [u^g,u^{g'}]=1\quad(g,g'\in G).
\]
Indeed, for any finite set of requirements, include the indicated elements
of $G$ in $K$ as well and choose $u\in W_K$ moved by $x$. Then
$W=\vect{u^g\mid g\in G}$ in the extension proves the claim. In particular
$G$ embeds in the group of units of $\F_p G/\cK$.

\remarkhead{The norm identity.}
For $u\in W$ and $g\in G$, expand $(gu)^q=1$ in $G^*$. Since $g^q=1$,
we obtain, in additive notation on $W$,
\begin{equation}\label{norm}
      0=(u)(1+g+\cdots+g^{q-1})=(u)D_g^{q-1}.
\end{equation}
Here $1+X+\cdots+X^{q-1}=(X-1)^{q-1}$ in $\F_p[X]$.
Thus $D_g^{q-1}\in\cK$ for every $g\in G$.

\remarkhead{A finite version.}
If $K\leq G$ is finite and $\alpha\in\F_p K\setminus\cK$, there is a finite
elementary abelian $W_0\leq G$ normalized by $K$ such that $(W_0)\alpha\ne0$.
Indeed choose $u\in W$ with $(u)\alpha\ne0$ in an extension. The conditions
$u^p=1$, pairwise commutation of the $u^k$ for $k\in K$, and $(u)\alpha\ne0$
are first order over $K$. For the last condition write out the finite product
of powers of the $u^k$. Take a witness in $G$ and let $W_0$ be generated by
its $K$-conjugates.

\step{faithful}{4. The faithful quotient}{The faithful quotient.}
Choose an $\Aut(G)$-invariant two-sided ideal $M$ of $\F_p G$
containing $\cK$, maximal subject to
\[
                 G\longrightarrow R^\times,\qquad
                   g\longmapsto g+M,\qquad R=\F_p G/M
\]
being injective. This amounts to requiring that $D_g\notin M$ whenever
$g\ne1$. Step~\ref{test} supplies one such ideal and unions of chains preserve
the condition, so Zorn's lemma applies. Identify $G$ with its image in $R^\times$.

\noindent\emph{Which identities pass to $R$?}\enspace
For $\alpha\in\F_p G$, we have
\begin{equation}\label{direction}
  (W)\alpha=0\text{ for every pair }(G^*,W)
     \quad\Longrightarrow\quad\alpha\in\cK\subseteq M
     \quad\Longrightarrow\quad\alpha=0\text{ in }R.
\end{equation}
We have no reason to assume that $M$ annihilates each $W$. In particular
we shall use $W$ as an $\F_p G$-module without assuming that it is an
$R$-module.

\remarkhead{Passing to an elementary extension.}
For a countable $G^*\succcurlyeq G$, take any isomorphism $G\to G^*$ and
transport $M$ to an ideal $M^*$ of $\F_p G^*$. This is independent of the
isomorphism by invariance of $M$. Put $R^*=\F_p G^*/M^*$. The group $G^*$
embeds in $(R^*)^\times$. We also have a canonical inclusion $R\subseteq R^*$.

\pagebreak[3]
Indeed, for each fixed list $\lambda_1,\ldots,\lambda_j\in\F_p$, the relation
\[
                  \lambda_1g_1+\cdots+\lambda_jg_j=0
                        \quad\text{in }R
\]
is invariant under $\Aut(G)$, hence definable without parameters
in the pure group. By transport the same formula describes vanishing in $R^*$.
By elementarity it has the same truth value on tuples from $G$. Thus
$M^*\cap\F_p G=M$, as required. In particular we may impose any fixed finite
algebra identity on group elements by a formula in the language of groups.

\step{top}{5. The augmentation ideal}{The augmentation ideal.}
For $P\leq G$ write $I_P$ for the kernel of the augmentation map
$\F_p P\to\F_p$, $\sum\lambda_g g\mapsto\sum\lambda_g$. Write $I(P)$ for
its image in the quotient algebra under consideration. Thus
\[
            I(P)=\Span_{\F_p}\{D_g\mid g\in P\}.
\]
The space $I(P)$ is an ideal of the image of $\F_p P$ and need not be an
ideal of $R$. In equalities inside $R$, products with $\F_p P$ use this image.
We use $I_P$ itself when acting directly on a conjugation module.

Let $m$ be least such that $D_g^m=0$ in $R$ for every $g\in G$. We claim that
\begin{equation}\label{top-power}
                  h<m<q,\qquad I(G)=\sum_{g\in G}R D_g^{m-1}.
\end{equation}
By~\eqref{norm} we have $m\leq q-1$. Some $g$ has order $q$, so that
$D_g^h=g^h-1\ne0$ by faithfulness. This proves the inequalities.
In particular $q=2$ is already excluded.

Every nonzero $\Aut(G)$-invariant two-sided ideal $J$ of $R$
contains $I(G)$. Indeed, by maximality of $M$ the characteristic subgroup
$\{g\in G\mid D_g\in J\}$ is nontrivial, hence all of $G$.
The sum in~\eqref{top-power} is a nonzero invariant left ideal by minimality
of $m$. It is a two-sided ideal, since
$D_g^{m-1}x=xD_{g^x}^{m-1}$ for $x\in G$ and $G$ spans $R$.
It is contained in $I(G)$, proving equality.

\step{perfect}{6. A perfect subgroup attached to b}{A perfect subgroup attached to $b$.}
For $b\in G$ let $Q_b$ be the largest perfect subgroup $P\leq G$ satisfying
\begin{equation}\label{perfect-conditions}
 D_bI(P)=I(P)D_b=0,\qquad I(P)=\sum_{g\in P}\F_p P\,D_g^{m-1}
                           \quad\text{in }R .
\end{equation}
The trivial subgroup qualifies. If $P$ is generated by a family of such
subgroups, each lies in $P'$, so $P$ is perfect. The annihilations extend by
\begin{equation}\label{difference}
                D_{xy}=D_x+xD_y=D_x\,y+D_y .
\end{equation}
The sum in~\eqref{perfect-conditions} is a two-sided ideal in the image of
$\F_p P$ as above. It contains all the generating differences, hence equals
$I(P)$. This proves existence.

For $\sigma\in\Aut(G)$ we have $Q_b^\sigma=Q_{b^\sigma}$.
Thus $Q_b$ is definable over $b$ and Step~\ref{powers} applies. Put
\begin{equation}\label{T}
             I_b=I(Q_b),\qquad T=\{b\in G\setminus\{1\}\mid b\in Q_b\}.
\end{equation}
For $b\in T$ we have $D_b\in I_b$, hence $D_b^2=0$. Also $D_bD_g=D_gD_b=0$
for all $g\in Q_b$, so by faithfulness $b\in Z(Q_b)$. We call an element
$b$ \emph{quadratic} if $D_b^2=0$. Our two remaining tasks are to prove that
$T\ne\varnothing$ and that every element of $T$ is a toastie.

\step{centralizers}{7. Centralizers of finite sets}{Centralizers of finite sets.}
Let $F_0\subseteq G$ be finite. We claim that we can find a finite subgroup
$F$ containing $F_0$ and a normal subgroup $H$ of $C=C_G(F)$ such that
\begin{equation}\label{centralizer-estimate}
           C/H\text{ is nilpotent},\qquad
           D_vI(H)=I(H)D_v=0\qquad(v\in F_0).
\end{equation}
We may require $F$ to contain any prescribed finite set of additional elements.

Let $s=p^{\nu_p(m)}$ be the largest power of $p$ dividing $m$, and put
$k=q/s-1$. Since $h<m<q$ and $h=q/p$, we have $s\mid h$, $m-s\geq1$
and $p\nmid m/s$.

\remarkhead{Using perfectness.}
For a perfect group $P$ we have $I_P^2=I_P$. Indeed, modulo $I_P^2$ the
map $g\mapsto D_g$ is a homomorphism to an additive group
by~\eqref{difference}, so is trivial. The equality persists in every image.
Thus $I(G)=I(G)^k$. By~\eqref{top-power},
\[
         I(G)=\sum_{g\in G}R D_g^{m-1}
             \ \subseteq\ \sum_{g\in G}R D_g^{m-s}\ \subseteq\ I(G).
\]
Since $G$ spans $R$, write each $D_v$, $v\in F_0$, as a finite linear
combination of products
\[
           c_1D_{g_1}^{m-s}\cdots c_kD_{g_k}^{m-s}
                   \qquad(c_i,g_i\in G).
\]
Take $F$ to contain $F_0$, the prescribed elements and all the $c_i,g_i$
used in these expressions. Local finiteness allows us to take $F$ finite.

\remarkhead{The calculation in the centralizer.}
Take $x\in C$ and put $Y=D_x^s=D_{x^s}$. For $g\in F$, $g$ and $x$ commute.
In the commutative image of $\F_p\vect{g,x}$ we have
\[
 \begin{aligned}
    0=D_{gx}^m
      &=(D_g+gD_x)^m=(D_g^s+g^sY)^{m/s}\\
      &=D_g^m+\frac{m}{s}D_g^{m-s}g^sY+Y^2r
 \end{aligned}
\]
for some $r$ in that image. Since $D_g^m=0$, $g^s$ is a unit and $m/s$ is
nonzero in $\F_p$, it follows that $D_g^{m-s}Y\in Y^2R$.
This explains the choice of $s$. Expanding directly in $D_x$ would lose the
linear term whenever $p\mid m$.

All factors of the displayed products commute with $Y$. For $j\geq1$,
\[
                 c_iD_{g_i}^{m-s}Y^jR\subseteq Y^{j+1}R .
\]
Reading each product from right to left gives $D_vY\in Y^{k+1}R=0$,
since $Y^{k+1}=D_x^q=0$. Also $YD_v=0$ by commutation. Put
\[
                           H=\vect{x^s\mid x\in C}.
\]
The two annihilations in~\eqref{centralizer-estimate} follow from~\eqref{difference}.
The subgroup $H$ is characteristic in $C$ and definable over $F$. The quotient
$C/H$ is finite or \oc{} and has exponent dividing $s$. Since $s\mid h$, it is soluble by
minimality of $q$, hence nilpotent by Step~\ref{least}.

\step{finite}{8. A finite approximation}{A finite approximation.}
Fix $1\ne t\in G$. We shall prove that for every finite $F_0\subseteq G$
there is an element $a\in G$ of order $p$ such that
\begin{equation}\label{approx}
         a\in\vect{t^x\mid x\in C_G(a)},\qquad
         D_aD_v=D_vD_a=0\quad(v\in F_0).
\end{equation}
The second condition will give the annihilations in~\eqref{perfect-conditions}
for the original group inside an elementary extension. The first will put
the element we obtain inside the perfect subgroup $Q_a$ of the extension.

In $R$ put
\[
 J=\bigcup_{\substack{B\subseteq G\\ B\ {\rm finite}}}
       \big\{r\in R\mid D_xr=0\ \text{for all }x\in C_G(B)
                                             \text{ with }x^p=1\big\}.
\]
This is a directed union of right ideals, invariant under $\Aut(G)$.
In particular it is invariant under conjugation by $G$. As $gr=(grg^{-1})g$
and $G$ spans $R$, it is a two-sided ideal.

\noindent\emph{Case 1. $J\ne0$.}\enspace
By Step~\ref{top}, $I(G)\subseteq J$. Choose a finite subgroup $K$ containing
$t$, $F_0$ and finite sets witnessing $D_v\in J$ for $v\in F_0$.
The nontrivial normal subgroup $\vect{t}^K$ meets $Z(K)$ in an element $a$
of order $p$. As $K\leq C_G(a)$ the first condition of~\eqref{approx} holds.
The choice of $K$ gives $D_aD_v=0$, and $D_vD_a=0$ by commutation.

\remarkhead{Case 2. $J=0$.}
Choose $F,H$ as in Step~\ref{centralizers} with $t\in F$. Put $C=C_G(F)$,
take $c\geq1$ with $\gamma_{c+1}(C)\leq H$, and write $n=|F|$.
For any $0\ne r\in R$ and finite $B\subseteq G$ we can find $x\in C_G(B)$
of order $p$ with $D_xr\ne0$, since $J=0$. Starting with $D_t\ne0$, apply
this observation $cn$ times, always including $F$ and all previously chosen
elements in $B$. We obtain a finite elementary abelian subgroup
$A=\vect{x_1,\ldots,x_{cn}}\leq C$ with
\[
                     D_tD_{x_1}\cdots D_{x_{cn}}\ne0\quad\text{in }R,
\]
since all the $x_i$ commute with $t$ and one another.

The corresponding product in $\F_p[FA]$ lies outside $M$, hence outside $\cK$.
By the finite version of Step~\ref{test}, there is a finite elementary abelian
$W\leq G$ normalized by $FA$ with $(W)D_t I_A^{cn}\ne0$.
We are now using the conjugation action on $W$. Put
\[
                   V=\sum_{k\in F}(W)D_{t^k},\qquad U=C_V(F).
\]
Both spaces are $F$- and $A$-invariant, since $A$ centralizes $F$ and $F$
permutes the summands in $V$. We have $(V)I_A^{cn}\ne0$.

\remarkhead{Finding a fixed point.}
We claim that $(U)I_A^c\ne0$. Put
\[
       V_j=\{w\in V\mid (w)I_F^j=0\}.
       \qquad 0=V_0\leq V_1=U\leq\cdots\leq V_n=V .
\]
Indeed $I_F^n=0$, since $I_F$ is nilpotent and the nonzero powers decrease
strictly in dimension, starting with $\dim_{\F_p} I_F=n-1$.
If $(U)I_A^c=0$, then for $j\geq1$,
\[
           (V_j)I_A^cI_F^{j-1}=(V_j)I_F^{j-1} I_A^c
                         \subseteq (U)I_A^c=0 .
\]
Thus $(V_j)I_A^c\subseteq V_{j-1}$, giving $(V)I_A^{cn}=0$, a contradiction.

Take $0\ne a\in(U)I_A^c$. In group notation $a$ has order $p$ and
\[
                   a\in[U,{}_c A]\leq\gamma_{c+1}(C)\leq H ,
\]
since $U,A\leq C$. This gives both annihilations by~\eqref{centralizer-estimate}.
Also $a\in U\leq W$, so $a$ centralizes $F$ and $W$. Every generator of $V$
is of the form
\[
                [w,t^k]=(t^{kw})^{-1}t^k,\qquad w\in W,\ k\in F.
\]
Both $k$ and $kw$ belong to $C_G(a)$. Thus $a\in V\leq\vect{t^x\mid x\in C_G(a)}$,
as required.

\step{generate}{9. The set T generates G}{The set $T$ generates $G$.}
For pairs $(t,a)$ satisfying the membership condition in~\eqref{approx},
the least number of conjugates of $t$ and $t^{-1}$ needed, with conjugators
centralizing $a$, is constant on each orbit of $\Aut(G)$.
There are finitely many orbits, so a single bound suffices. The resulting
finite disjunction of word formulas expresses the membership condition.
For each $v\in G$ add the formula $D_aD_v=D_vD_a=0$, definable by
Step~\ref{faithful}. By~\eqref{approx} these requirements, together with
$a^p=1$ and $a\ne1$, are finitely satisfiable in $G$. Compactness gives a countable
$G^*\succcurlyeq G$ and an element $a\in G^*$ of order $p$ such that
\begin{equation}\label{compact}
 a\in\vect{t^x\mid x\in C_{G^*}(a)},\qquad
                  D_aI(G)=I(G)D_a=0\quad\text{in }R^* .
\end{equation}

Notice that $a$ centralizes the original $G$. In particular $a\notin G$,
since $Z(G)=1$. Form $Q_a$ inside $G^*$. The original $G$ is perfect and
satisfies~\eqref{perfect-conditions} for $a$, by~\eqref{compact}
and~\eqref{top-power} in $R\subseteq R^*$. Thus $G\leq Q_a$.
Here it is important that Step~\ref{perfect} allows arbitrary perfect
subgroups. For $x\in C_{G^*}(a)$ we have $Q_a^x=Q_{a^x}=Q_a$, whence
\[
 a\in\vect{t^x\mid x\in C_{G^*}(a)}
           \leq\vect{G^x\mid x\in C_{G^*}(a)}\leq Q_a .
\]
An isomorphism $G^*\to G$ identifies $R^*$ with $R$ by Step~\ref{faithful}
and carries $a$ to an element of $T$. Since $T$ is invariant under
$\Aut(G)$, characteristic simplicity gives $G=\vect{T}$.

\step{fixed}{10. The fixed-vector lemma}{The fixed-vector lemma.}
Fix $b\in T$ and a pair $(G^*,W)$ as in Step~\ref{test}.
We know that $D_b I_b=I_bD_b=0$. We want to replace $b$
by $b^u$, for $u\in W$, keeping $I_b$ unchanged. The difficulty is that
$Q_b$ normalizes $W$, whereas we do not know that $W$ normalizes $Q_b$.
We isolate the algebraic argument that we need.

\begin{lemma}\label{fixed-lemma}
Let $L$ be a group of exponent dividing $q=p^e$,
$h=q/p$, and let $R'$ be a unital quotient of $\F_p L$ in which $D_x^m=0$
for every $x\in L$, where $2\leq m<q$. Let $P\leq L$ be perfect and
assume that, for some $r$,
\begin{equation}\label{fixed-ass}
       P=\{x_1^h\cdots x_r^h\mid x_1,\ldots,x_r\in P\},
        \qquad I(P)=\sum_{g\in P}\F_p P\,D_g^{m-1}\quad\text{in }R'.
\end{equation}
If $W\leq L$ is elementary abelian and normalized by $P$, then for
every right $R'$-module $X$ we have
\begin{equation}\label{fixed-eq}
                      C_X(P)\leq C_X([W,P]).
\end{equation}
\end{lemma}

\noindent
Here $C_X(P)$ is the space of vectors fixed by every element of $P$.
Equivalently, we claim that $C_X(P)$ is invariant under $W$. Indeed, if
$v\in C_X(P)$, $u\in W$ and $g\in P$, then
\[
                   (vu)g=vgu^g=vu^g=v[u,g]u ,
\]
where the last equality uses commutativity of $W$. Thus $(vu)g=vu$
if and only if $v[u,g]=v$.

\begin{proof}
Put $D=[W,P]$. Using the conjugation action on $W$ and the perfectness
of $P$, we have
\[
              D=(W)I_P=(W)I_P^2=(D)I_P=[D,P].
\]
Fix $0\ne v\in C_X(P)$. As in Part~I, we evaluate at one vector. Identify
$v\F_p D$ with the commutative algebra
\[
       S=\F_p D/\Ann_{\F_p D}(v),\qquad \Ann_{\F_p D}(v)=\{\alpha\in\F_p D\mid v\alpha=0\}.
\]
Conjugation by $P$ acts on $S$, since $v\alpha^g=(v\alpha)g$ for $g\in P$.
In particular the identification by evaluation respects the actions of $P$.
Let $J$ be the image of $I_D$ in $S$. We have to show that $J=0$.
Indeed $D_u=0$ in $S$ means precisely that $vu=v$. Here the module $X$
is arbitrary. We have no categoricity hypothesis on the ring of germs.

\remarkhead{The action on $J/J^2$.}
We do the calculation for any $P$-invariant subgroup $E\leq D$, as we
shall need it twice. Write $J_E$ for the image of $I_E$ in $S$, a
$P$-invariant subalgebra. We claim that
\begin{equation}\label{filtration}
                         (J_E)I_P\subseteq J_E^2 .
\end{equation}
For $u\in E$ and $g\in P$, expand in $X$
\[
                  0=vD_{ug}^m=v(D_g+D_u g)^m .
\]
Every word beginning with $D_g$ vanishes on $v$. Every word containing
at least two occurrences of $D_u$ takes $v$ into $vI_E^2$. Indeed, expand
the $D_g$ and move all group elements of $P$ to the left, using
$D_u g=gD_{u^g}$ and $E^P=E$. The only remaining word gives
\[
               vD_u gD_g^{m-1}\in vI_E^2,\qquad
               vD_u D_g^{m-1}\in vI_E^2 ,
\]
the second inclusion following by multiplication by $g^{-1}$ on the right.
Since the $D_u$ span $I_E$, we see that $D_g^{m-1}$ kills the whole of
\[
                  J_E/J_E^2\ \simeq\ vI_E/vI_E^2
                         \qquad\text{for each }g\in P .
\]
The right hand side is a $P$-subquotient of $X$, so its action factors
through the image of $\F_p P$ in $R'$. Every left multiple of $D_g^{m-1}$
by an element of $\F_p P$ also kills this quotient. The second equality
of~\eqref{fixed-ass} now gives~\eqref{filtration}.

For $E=D$, the map $u\mapsto D_u+J^2$ from $D$ to the additive group of
$J/J^2$ is a $P$-equivariant homomorphism by~\eqref{difference}, with spanning
image. Since $P$ acts trivially on the target, the map kills $[D,P]=D$.
Consequently
\begin{equation}\label{idempotent}
                              J=J^2 .
\end{equation}

\noindent\emph{A uniform bound.}\enspace
If $D$ were finite, $J$ would be nilpotent and~\eqref{idempotent} would give
$J=0$ at once. In general we know only that $J$ is locally nilpotent. We
shall show that, for each $u\in D$, all the differences $D_{u^g}$, $g\in P$,
belong to a single nilpotent ideal of $S$.

For $g\in P$ let $J_g$ denote the ideal of $S$ generated by the $D_w$
with $w\in[D,g]$. We first prove
\begin{equation}\label{bound}
                J_g^N=0\qquad(g\in P),\qquad N=1+r(q-2).
\end{equation}
Fix $a\in P$. Write $s_i=1+a+\cdots+a^{i-1}$ for $i\geq1$ and $s_0=0$.
These sums act by conjugation on the elementary abelian group $D$.
In multiplicative notation $u^{s_i}=u u^a\cdots u^{a^{i-1}}$, with
$u^{s_0}=1$. Thus $(au)^i=a^i u^{s_i}$. As $m\leq q-1$, the norm identity
gives, for every $u\in D$,
\begin{equation}\label{norm2}
                 0=vD_{au}^{q-1}=\sum_{i=0}^{q-1} v a^i u^{s_i}.
\end{equation}

Choose $w_1,\ldots,w_{q-1}\in D$ independently. For $j=1,\ldots,q-1$ in
turn apply to the two sides of~\eqref{norm2}, as functions of $u$, the
operation
\[
                          f(u)\longmapsto f(uw_j)-f(u)w_j^{s_j}.
\]
The $i$th summand acquires the right factor $w_j^{s_i}-w_j^{s_j}$. Indeed,
$(uw_j)^{s_i}=u^{s_i}w_j^{s_i}$, and the factors already obtained commute
with $w_j^{s_j}$ since $D$ is abelian. More precisely, after $k$ steps the
$i$th term is
\[
              v a^i u^{s_i}\prod_{j=1}^k(w_j^{s_i}-w_j^{s_j}).
\]
It vanishes as soon as $1\leq i\leq k$. For $k=q-1$ only the term $i=0$
can remain. We obtain
\begin{equation}\label{norm-product}
                      v\prod_{j=1}^{q-1}(1-w_j^{s_j})=0 .
\end{equation}

Write $j=p^t l$ with $p\nmid l$. On $D$ we have
\[
         s_j=(a-1)^{p^t-1}
            \big(1+a^{p^t}+\cdots+a^{(l-1)p^t}\big).
\]
The second factor is invertible, since it has value $l\ne0$ in $\F_p$ at
$a=1$ and $(a-1)^q=0$. As $j<q$ we have $p^t\leq h$. Hence the image of
every $s_j$ contains $(D)(a-1)^h=[D,a^h]$. We may therefore prescribe the
$w_j^{s_j}$ independently in $[D,a^h]$. By~\eqref{norm-product} every
product of $q-1$ of the generating differences vanishes in $S$, so
$J_{a^h}^{q-1}=0$.

For $g=g_1\cdots g_r$ with each $g_i$ an $h$th power, the identity
\[
                  g-1=\sum_{i=1}^{r}g_1\cdots g_{i-1}(g_i-1)
\]
on $D$ gives $[D,g]\leq\prod_i[D,g_i]$. By~\eqref{difference},
$J_g\subseteq\sum_i J_{g_i}$. A product of $1+r(q-2)$ terms from these
ideals uses some ideal at least $q-1$ times. Commutativity of $S$ proves
\eqref{bound}.

\remarkhead{A nilpotent ideal containing an orbit.}
Fix $u\in D$. By~\eqref{idempotent}, $J=J^N$. In $S$, express $D_u$ as a
finite linear combination of products of $N$ differences $D_w$, $w\in D$.
Let $B$ be the ideal of $S$ generated by the finitely many differences
occurring in this expression. If there are $j$ of them, then $B^{1+j(p-1)}=0$,
since $D_w^p=0$ and $S$ is commutative.

Conjugate the expression for $D_u$ by $g\in P$. Each factor becomes
\[
                  D_{w^g}=D_w+wD_{[w,g]},\qquad wD_{[w,g]}\in J_g .
\]
Terms in which every factor has been replaced by the second summand vanish
by~\eqref{bound}. Every other term contains one of the original generators
of $B$. We conclude that $D_{u^g}\in B$ for every $g\in P$.

\noindent\emph{Using perfectness once more.}\enspace
We need not assume that $B$ is $P$-invariant. Take
$E=\vect{u^g\mid g\in P}$. By~\eqref{difference} we have $J_E\subseteq B$,
so the $P$-invariant subalgebra $J_E$ is nilpotent. By~\eqref{filtration},
$P$ acts trivially on $J_E/J_E^2$. Multiplying $i$ factors shows that $P$
acts trivially on each $J_E^i/J_E^{i+1}$. In other words,
$(J_E^i)I_P\subseteq J_E^{i+1}$. Since $I_P^j=I_P$ for every $j\geq1$,
we obtain, for $j$ sufficiently large,
\[
                     (J_E)I_P=(J_E)I_P^j\subseteq J_E^{j+1}=0 .
\]
In particular $D_{u^g}=D_u$ in $S$, so $vu^g=vu$ in $X$. Multiplication by
$u^{-1}$ on the right gives $v[u,g]=v$, since $D$ is abelian.
As $u\in D$ was arbitrary, $v$ is fixed by $[D,P]=D$.
\end{proof}

\step{conjugation}{11. Conjugation by elements of W}{Conjugation by elements of $W$.}
Fix $b\in T$ and a pair $(G^*,W)$ as in Step~\ref{test}. We work in $R^*$.
We claim that
\begin{equation}\label{transport}
                  D_{b^u}I_b=I_bD_{b^u}=0\qquad(u\in W).
\end{equation}
Apply Step~\ref{fixed} with $L=G^*$, $R'=R^*$ and $P=Q_b$ in the
\emph{original} group $G$. Then $P$ normalizes $W$. The two hypotheses
in~\eqref{fixed-ass} follow from~\eqref{power-width}
and~\eqref{perfect-conditions}, since $R\subseteq R^*$. The uniform
identity $D_x^m=0$ holds for every $x\in G^*$ by transport.

Take $X=R^*$ as a right module over itself. Since $D_b I_b=0$, the vector
$D_b$ is fixed by $P$. By the lemma $D_bu$ is fixed by $P$ as well. Hence
\[
                        D_{b^u}I_b=u^{-1}D_buI_b=0.
\]
For the other equality use the surjection $\F_p G^*\to(R^*)^{\mathrm{op}}$
given on group elements by $x\mapsto x^{-1}$. Indeed,
$D_{x^{-1}}=-x^{-1}D_x$, and as $g$ ranges over $P$ so does $g^{-1}$.
The left and right spans of the $D_g^{m-1}$ over $\F_p P$ agree, since
$D_g^{m-1}y=yD_{g^y}^{m-1}$ for $y\in P$. Thus the hypotheses persist
in the opposite algebra. In the opposite algebra the vector corresponding to $D_b$ is
$D_{b^{-1}}=-D_b$ since $D_b^2=0$. It is fixed by $P$ because $I_bD_b=0$.
The first equality there gives $I_bD_{(b^u)^{-1}}=0$ in $R^*$.
Multiplication by $b^u$ on the right gives~\eqref{transport}.

For any $c\in T$ and $z\in W$, we have $D_c\in I_c$ and $D_c^2=0$.
Applying~\eqref{transport} to $c$ we obtain
\[
               0=D_{c^z}D_c=z^{-1}D_c(1+D_z)D_c=z^{-1}D_cD_zD_c .
\]
Consequently, using $c^{-1}=1-D_c$,
\begin{equation}\label{triple}
        D_cD_zD_c=0,\qquad
        D_{z^c}=(1-D_c)D_z(1+D_c)=D_z+D_zD_c-D_cD_z .
\end{equation}
These identities hold also in characteristic two.

\step{annlemma}{12. Quadratic elements}{Quadratic elements.}
We need the following implication for $z\in G^*$,
\begin{equation}\label{ann-lemma}
       D_z^2=0,\quad I_bD_zI_b=0
                       \quad\Longrightarrow\quad I_bD_z=D_zI_b=0.
\end{equation}
Write $I=I_b$, $Z=D_z$ and, for $g\in Q_b$, put $X=D_g$.
By perfectness and~\eqref{perfect-conditions},
\[
         I=I^2=\sum_{g\in Q_b} I D_g^{m-1}
              =\sum_{g\in Q_b}D_g^{m-1} I .
\]
Expand $0=I D_{gz}^m=I(X+gZ)^m$. The term with no $Z$ is zero.
If the first $gZ$ is followed by $X$, the term vanishes by $IZI=0$,
since the factor before $Z$ belongs to $I$. If it is followed by $gZ$,
use $IZgZ=IZ^2+IZXZ=0$. Thus only a single $gZ$ in the last position
can contribute. It follows that
\[
                       0=IX^{m-1}gZ=IX^{m-1}Z ,
\]
since $g=1+X$ and $X^m=0$. Summing gives $IZ=0$.

For the other side expand $0=D_{zg}^m I=(X+Zg)^m I$.
If the last $Zg$ is preceded by $X$, use $XZI=0$. If it is preceded by
$Zg$, use $ZgZI=Z^2I+ZXZI=0$. Thus $0=ZgX^{m-1}I=ZX^{m-1}I$.
Summing gives $ZI=0$, as required.

\step{commutator}{13. Conjugating a commutator}{Conjugating a commutator.}
Fix $b\in T$ and keep the pair $(G^*,W)$ arbitrary. Consider the subset
\[
            E_b=\{z\in W\mid D_z^2=0,\quad I_bD_z=D_zI_b=0\}.
\]
We shall show that $E_b$ contains every $G$-conjugate of every $[u,b]$
with $u\in W$. The point of keeping both annihilations in the definition
of $E_b$ is that they will give the hypothesis $I_bD_{z^c}I_b=0$
of~\eqref{ann-lemma} after conjugation.

\remarkhead{The initial commutator.}
Let $u\in W$ and put $v=[u,b]=(b^u)^{-1}b\in W$.
By~\eqref{transport}, both $D_b$ and $D_{b^u}$ annihilate $I_b$ on both
sides. Since $D_b\in I_b$, their two products are zero. Also $D_b^2=0$,
hence $D_{b^u}^2=0$ by conjugation. We obtain
\[
                D_v=(1-D_{b^u})(1+D_b)-1=D_b-D_{b^u}.
\]
Thus $D_v^2=0$ and $I_bD_v=D_vI_b=0$. This proves $v\in E_b$.

\remarkhead{Conjugation by a generator.}
Suppose $z\in E_b$ and take $c\in T$. Since $G$ normalizes $W$, we have
$z^c\in W$. By~\eqref{triple},
\[
             I_bD_{z^c}I_b
                 =I_b(D_z+D_zD_c-D_cD_z)I_b=0 .
\]
Indeed each term has a factor $I_bD_z$ or $D_zI_b$. Moreover
$D_{z^c}^2=c^{-1}D_z^2c=0$. Step~\ref{annlemma} now gives
$I_bD_{z^c}=D_{z^c}I_b=0$. Hence $E_b^c\subseteq E_b$, with equality
since $c$ has finite order.

By Step~\ref{generate}, $G=\vect{T}$. Therefore $[u,b]^g\in E_b$ for every
$g\in G$. As $D_b\in I_b$, every $z\in E_b$ satisfies
$D_bD_z=D_zD_b=0$, so $[z,b]=1$ by faithfulness of $R^*$ on $G^*$. We
have proved the group identity
\begin{equation}\label{group-identity}
                         [[u,b]^g,b]=1
                           \qquad(u\in W,\ g\in G).
\end{equation}

\step{sandwich}{14. A second-order element}{A second-order element.}
So far we have used $W$ as a subgroup of $G^*$, computing in $R^*$.
Now let the original $G$ act on $W$ by conjugation. In multiplicative
notation~\eqref{group-identity} says
\[
                 (u)(b-1)g(b-1)=[[u,b]^g,b]=1 .
\]
Thus the element $(b-1)g(b-1)$ of the \emph{full group algebra} $\F_p G$
annihilates every $W$ of Step~\ref{test}. By~\eqref{direction} it lies in
$\cK\subseteq M$. We have shown that $D_bgD_b=0$ in $R$ for every $g\in G$,
without using an action of $R$ on $W$. Since $G$ spans $R$, we have
\begin{equation}\label{second-order}
                              D_b R D_b=0 .
\end{equation}
Thus $D_b$ is a second-order element in the sense of
\cite[Definition~2.14]{delbeetraustason2026}. Compare~\eqref{second} in Part~I, where we
started with a toastie.

\step{endproof}{15. The contradiction}{The contradiction.}
For every $g\in G$, equation~\eqref{second-order} gives
\[
          D_bD_{b^g}=D_bg^{-1}D_bg=0,\qquad
          D_{b^g}D_b=g^{-1}D_bgD_b=0 .
\]
It follows by faithfulness that $[b,b^g]=1$. By~\eqref{toastie}, $b$ is
a toastie. We have proved
\[
                     \varnothing\ne T\subseteq S(G)\setminus\{1\},
\]
contradicting~\eqref{no-toast}. Hence every \oc{} $p$-group is soluble
and therefore nilpotent by Step~\ref{least}. This proves the theorem for
every prime $p$.\hfill\qedsymbol
\end{enumerate}

\section*{The characteristically simple groups}
\begin{corollary*}
An infinite countable \oc{} characteristically
simple group is elementary abelian or is isomorphic to $B(F)$ or $B^-(F)$ for
some finite nonabelian simple group $F$.
\end{corollary*}

\begin{proof}
Here $B(F)$ is the group of continuous maps from Cantor space to the discrete
group $F$ under pointwise multiplication, and $B^-(F)$ consists of those maps
taking the value $1$ at a fixed point. By Wilson's reduction~\cite{wilson1981},
recalled in~\cite[Fact~0.1]{DobrowolskiKrupinski2012}, it remains only to consider a $p$-group.
By the theorem it is nilpotent. Its centre is nontrivial and characteristic,
so the group is abelian, hence elementary abelian.
\end{proof}

\AtBeginEnvironment{thebibliography}{\raggedright}
\bibliographystyle{plain}
\bibliography{biblio}

\end{document}

%% file: preamble.tex
\usepackage{anysize}

\usepackage{lineno}
\linenumbers

\usepackage[T1]{fontenc}
\usepackage[style=french]{csquotes}

\usepackage{amssymb,latexsym}
\usepackage{amsmath,amsthm}
\usepackage{amsfonts,mathrsfs}
\usepackage{mathtools}

\IfFileExists{stmaryrd.sty}{\usepackage{stmaryrd}}{}

\usepackage{mathptmx} 

\usepackage{halloweenmath}

\usepackage{multicol}

\usepackage[dvipsnames]{xcolor}
\usepackage{tikz-cd}

\usepackage{todonotes}

\usepackage[all]{xy}
\usepackage{graphicx}

\usepackage{url}
\usepackage{hyperref}
\hypersetup{
    colorlinks,
    citecolor=blue,
    filecolor=blue,
    linkcolor=blue,
    urlcolor=blue
}

\usepackage{enumitem}

\IfFileExists{ytableau.sty}{\usepackage{ytableau}}{}

\usepackage{listings}
\usepackage{color}

\usepackage{forest}

\usepackage{tabularray}
\UseTblrLibrary{diagbox}

\usepackage{etoolbox}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{corollary*}{Corollary}
\newtheorem*{conjecture*}{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand\F{\mathbb{F}}

\def\cK{\mathcal{K}}

\newcommand\fS{\mathfrak{S}}

\newcommand{\End}{\mathrm{End}}

\newcommand{\vect}[1]{\langle {#1} \rangle}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Span}{Span}

\newcommand{\afbf}[1]{\textbf{#1}}

\def\Ind{\setbox0=\hbox{$x$}\kern\wd0\hbox to 0pt{\hss$\mid$\hss}
\lower.9\ht0\hbox to 0pt{\hss$\smile$\hss}\kern\wd0}
\def\Notind{\setbox0=\hbox{$x$}\kern\wd0\hbox to 0pt{\mathchardef
\nn=12854\hss$\nn$\kern1.4\wd0\hss}\hbox to
0pt{\hss$\mid$\hss}\lower.9\ht0 \hbox to 0pt{\hss$\smile$\hss}\kern\wd0}

\def\indi#1{\mathop{\ \ \hbox to 0ex{\hss$\vert^{\hbox to 0ex{$\scriptstyle#1$\hss}}$\hss}
\lower1ex\hbox to 0ex{\hss$\smile$\hss}\ \ }}

\def\nindi#1{\mathop{\ \ \hbox to 0ex{\hss$\!\not{\vert}^{\hbox to 0ex{$\scriptstyle\,#1$\hss}}$\hss}
\lower1ex\hbox to 0ex{\hss$\smile$\hss}\ \ }}
